\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[title]{appendix}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Tammes deficit has exact order N to the power -5/6, on the sphere and on every curved closed surface},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\Lam}{\Lambda}
\allowdisplaybreaks[2]
\title{The Tammes deficit has exact order $N^{-5/6}$,\\ on the sphere and on every curved closed surface}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 3, 2027}

\begin{document}
\maketitle
\begin{abstract}
We prove that in the packing problem posed by Tammes in 1930 the greatest possible minimum distance $d_N$, geodesic or chordal, among $N$ points on the unit sphere falls short of $\sqrt{8\pi/(\sqrt3 N)}$ by a deficit between two positive constants times $N^{-5/6}$ for all large $N$.
The upper bound on this deficit goes back to Habicht and van der Waerden; the matching lower bound, whose order van der Waerden predicted, improves Zhang's bound of order $N^{-1+\eta/2}$ for some $\eta>0$ and shows that Jurain's normalized area loss does not tend to zero.
The same order holds on every smooth closed connected surface whose Gaussian curvature is not identically zero, where Zhang proved the upper bound.
The proof recovers three plane waves from a fine triangulation and shows that curvature makes their phases incompatible.
For the upper limit of $N^{5/6}$ times the spherical deficit we lower Zhang's bound from about $2.491$ to less than $1.729$. The main theorems are proved by hand; Lean checks three lemmas.

This work has not yet been reviewed by experts. The proofs, partial Lean formalization, code, reviews and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

Tammes~\cite{Tammes} asked how far apart $N$ points can be placed on a sphere.
Write $d_N$ for the greatest possible minimum geodesic distance among $N$ points on the unit sphere.
Comparison with the triangular lattice gives the leading term $d_N\sim\sqrt{8\pi/(\sqrt3N)}$; the analogous leading term for closed surfaces is a case of the best-packing asymptotics of Borodachov, Hardin and Saff~\cite[Chapter~13]{BHS}. The question is how large the deficit is.
We answer this question up to constants, on the sphere and on every closed surface that is not flat.

For a smooth connected closed Riemannian surface $M$ of area $A$ and Gaussian curvature $K$, call a set $h$-separated if any two distinct points in it are at geodesic distance at least $h$, and let $P_M(h)$ be the largest size of an $h$-separated set in $M$. Thus $d_N(M)=\max\{h:P_M(h)\ge N\}$ is the best separation of $N$ points.
The planar triangular lattice at spacing $h$ has area $bh^2$ per site, where $b=\sqrt3/2$.
Throughout, $M$ is such a surface, with area $A$ and curvature $K$.
We write $u\asymp_M v$ if $c_Mv\le u\le C_Mv$ with positive constants $c_M,C_M$ depending only on $M$; for $v>0$ this includes $u>0$. Subscripts on $O$ likewise list what the constant depends on, and $u\gtrsim v$ means $u\ge cv$ with $c>0$. Without a subscript the constants depend only on the data fixed in the context.

\begin{theorem}\label{thm:order}
If $K\not\equiv0$, then
\begin{equation}\label{eq:order}
 A-bh^2P_M(h)\asymp_M h^{2/3},\qquad
 \sqrt{A/(bN)}-d_N(M)\asymp_M N^{-5/6}
\end{equation}
as $h\downarrow0$ and $N\to\infty$, respectively. On the unit sphere both estimates hold also for chordal distance.
\end{theorem}

\paragraph{What was known.}
Fejes T\'oth~\cite{Fejes} proved a lower bound of order $N^{-3/2}$ for the spherical deficit in chordal distance, $\sqrt{4\pi/(bN)}-2\sin(d_N/2)$. The geodesic deficit $\sqrt{4\pi/(bN)}-d_N$ is smaller by an amount of the same order, so this bound does not show that it is positive.
Habicht and van der Waerden~\cite{HW} gave a construction with area loss $O(h^{2/3})$ at separation $h$, hence a deficit $O(N^{-5/6})$.
Van der Waerden~\cite{vdW} sharpened the constant, which in our normalization gives $\limsup_{N\to\infty}N^{5/6}(\sqrt{4\pi/(bN)}-d_N)\le3(4\pi)^{-2/3}(2\pi/\sqrt3)^{3/2}$, about $3.835$, and suggested that this order of loss is the best one can achieve.
B\"or\"oczky~\cite{B} also obtained the upper bound $O(N^{-5/6})$ and proved that the deficit divided by $N^{-3/2}$ tends to infinity.
For chordal separation $2a$ Jurain~\cite{Jurain} asked about the normalized loss $S(a)/a^{2/3}$, where $S(a)=4\pi-2\sqrt3\,a^2P_{\rm chord}(2a)$ and $P_{\rm chord}(2a)$ is the largest number of points on the unit sphere at pairwise chordal distance at least $2a$: whether it tends to zero, and if not, what its lower and upper limits are.
Recently Zhang~\cite[Theorem~1 and Corollary~7.2]{Zhang} proved, on every closed surface with $K\not\equiv0$, that the deficit $\sqrt{A/(bN)}-d_N(M)$ is at least of order $N^{-1+\eta/2}$ for some $\eta>0$ and at most of order $N^{-5/6}$, and gave an explicit curvature-dependent coefficient for the upper bound~\cite[Corollary~9.2]{Zhang}, about $2.491204$ on the unit sphere. Zhang notes that these results leave the sharp order open~\cite[Section~12]{Zhang}.

Thus the upper halves of~\eqref{eq:order} are known, and the new content of Theorem~\ref{thm:order} is the lower bound. It shows that $S(a)/a^{2/3}$ stays bounded away from zero, which answers the first part of Jurain's question; whether it converges remains open.
Our proof uses several ingredients of Zhang's paper.
Zhang bounds the total relative edge error $\sum|\ell_e/h-1|$ of the Delaunay mesh of a maximum packing, with edge lengths $\ell_e$, by its area loss~\cite[Section~10.2]{Zhang}, and introduces the comparison metric obtained by replacing each face by an equilateral triangle~\cite[Sections~4.3 and~6]{Zhang}. We use both, in the forms of Lemma~\ref{lem:cells} and Section~\ref{sec:waves}.
What was missing for the sharp order is a local lower bound on the edge error of the right size, Theorem~\ref{thm:mesh} below; this is the hard part of the paper.

\paragraph{Where the loss occurs.}
Fix the unit sphere $M_+$ and a closed connected surface $M_-$ of curvature $-1$, with respective areas $A_\pm$. By Lemma~\ref{lem:model} below, another choice of $M_-$ changes $D_-(s)$ only by $O(s)$. Write
\[
 D_\pm(s)=1-\frac{bs^2}{A_\pm}P_{M_\pm}(s),\qquad
 F_h(\kappa)=
 \begin{cases}
 D_+(h\sqrt{\kappa}) & \kappa>0,\\
 0 & \kappa=0,\\
 D_-(h\sqrt{-\kappa}) & \kappa<0.
 \end{cases}
\]
For example, a sphere of radius two has relative deficit $D_+(h/2)$.
In general, for $\kappa\ne0$, $F_h(\kappa)$ is the relative deficit at separation $h$, with the actual count, on the model of curvature $\kappa$, which is $M_\pm$ rescaled by $|\kappa|^{-1/2}$. At $\kappa=0$ the model is a fixed flat torus. Its relative deficit is $O(h)$, as shown in Appendix~\ref{app:tests}, and we set $F_h(0)=0$, since the error terms below absorb the difference.
These functions are Borel by monotonicity of the counts.
For any $h$-separated set $X\subset M$, define the signed measure $\mu_X=\dd A-bh^2\sum_{p\in X}\delta_p$ and write $Z_X(x,r)=\mu_X(B(x,r))/|B(x,r)|$ for its mean on an open geodesic disk.
An \emph{$N$-point optimizer} is an $N$-point subset of $M$ with minimum pairwise distance $d_N(M)$.
Theorem~\ref{thm:local} concerns small separations: in it $X$ is always an $h$-separated subset of $M$ with $0<h\le r_M/2$, where $r_M$ is the constant in the theorem, and $N$-point optimizers are taken for large $N$. If $\#X=P_M(h)$ we call $X$ a maximum packing. For $h$-separated sets that need not be maximum, the lower bound stated after~\eqref{eq:windows} is $Z_X(x,r)\ge F_h(K(x))-C_M(h/r+r^3)$.

\begin{theorem}\label{thm:local}
There is $r_M>0$ such that for $2h\le r\le r_M$ and $\#X=P_M(h)$, uniformly in $x$ and $X$,
\begin{equation}\label{eq:windows}
 Z_X(x,r)= F_h(K(x))+O_M(h/r+r^3).
\end{equation}
Every $h$-separated $X$ satisfies the corresponding lower bound.
For $f\in C^3(M)$ and $m=P_M(h)-\#X$,
\begin{equation}\label{eq:smooth}
 \int_M f\dd\mu_X=\int_M f F_h(K)\dd A+O_{M,f}(h^{3/4}+m h^2).
\end{equation}
For every $N$-point optimizer at $h=d_N(M)$ one has $m=O_M(h^{-1})$, so the error in~\eqref{eq:smooth} is $O_{M,f}(h^{3/4})$.
\end{theorem}

At $r=h^{1/4}$ the errors in~\eqref{eq:windows} balance.
Let $X$ be a maximum packing at separation $h$ or, with $h=d_N(M)$, an $N$-point optimizer. For $0\le f\in C^3(M)$, set $I_f=\int_M f|K|^{1/3}\dd A$. By~\eqref{eq:order} on the two models and~\eqref{eq:smooth},
\begin{equation}\label{eq:test}
 c I_f\le\liminf_{h\to0}h^{-2/3}\int_M f\dd\mu_X
 \le\limsup_{h\to0}h^{-2/3}\int_M f\dd\mu_X\le C I_f ,
\end{equation}
along any sequence of such $X$, with $c,C>0$ fixed by the models.
If $D_\pm(s)/s^{2/3}\to c_\pm$, dominated convergence gives the limit
$c_+\int_{K>0} f K^{1/3}\dd A+c_-\int_{K<0}f|K|^{1/3}\dd A$ for all $f\in C^3(M)$. For $K\ge0$ the spherical limit suffices. Existence and equality of these constants remain open. Corollary~\ref{cor:common} in Appendix~\ref{app:profiles} gives common subsequential limits for all surfaces.
Zhang's strip construction~\cite[Section~9]{Zhang} already gives an upper bound with sign-dependent curvature weights; Theorem~\ref{thm:local} expresses the local loss of every maximum packing, not only of a construction, through the two model counts.
In Appendix~\ref{app:strips} we modify Zhang's strips and lower the upper bound for the normalized spherical spacing deficit to $1.7289723\ldots$ (Proposition~\ref{prop:strips}).

\paragraph{Related work.}
Zhang~\cite[Theorem~2 and Corollary~7.2]{Zhang} shows that in a maximum packing at small separation $h$ every fixed open set containing a point of nonzero curvature has at least order $h^{-1}$ Delaunay vertices of degree below six and at least order $h^{-1}$ of degree above six, while the whole surface has $O(h^{-4/3})$ of each. For every large $N$ some $N$-point optimizer satisfies the corresponding bounds, of orders $\sqrt N$ and $N^{2/3}$, and every optimizer does when $d_{N+1}(M)<d_N(M)$.
On the sphere Henriksson~\cite[Theorem~2]{Henriksson} obtains the upper bound without this condition: for large $N$ every triangulation of the faces of the convex hull of every Tammes maximizer has $O(N^{2/3})$ vertices of degree other than six.
For minimizers of energies on the sphere, Bi~\cite[Corollary~1.3]{Bi} uses Zhang's equilateral replacement to show that, after the faces of the convex hull are triangulated, every fixed open patch of a minimizer of the logarithmic energy contains order $\sqrt N$ vertices of degree below six and order $\sqrt N$ of degree above six. Goel~\cite[Theorem~1.1]{Goel} proves the same for global minimizers of the Coulomb energy, the Thomson problem, by combining Zhang's comparison with the strain and energy bounds of Oxford~\cite[Section~3]{Oxford}.
Wang and Zhang~\cite{WZ} find a curvature obstruction in cubic integrals of eigenfunctions through a phase at a Fermat point; our phase argument in Section~\ref{sec:waves} uses finite differences instead, which tolerate an error controlled only in $L^1$.

The proofs of the geometric and analytic steps are written out below. The final phase contradiction, the conversion from counts to spacings and the finite patterns of Appendix~\ref{app:rows} are also checked in Lean; Section~\ref{sec:verification} describes exactly what is checked.

\section{Proof overview}\label{sec:overview}

The upper bounds in~\eqref{eq:order} come from a lattice in normal coordinates on cells of size $h^{1/3}$. For the lower bound we first reduce to the two models of constant curvature $\pm1$.
We compare a small disk on $M$ with a disk of the same central curvature on a model by expanding its radius slightly while keeping the separation fixed (Section~\ref{sec:local}). This gives Theorem~\ref{thm:local} and avoids any regularity assumption on the model counts, which jump.

On each model the area loss of a maximum packing controls the total absolute relative edge error of its Delaunay mesh (Lemma~\ref{lem:cells}). It therefore suffices to show that this error is at least $ch^{-2/3}$ in every disk of radius $20h^{1/3}$ (Theorem~\ref{thm:mesh}).
At this scale a relative metric change of order $h^{2/3}$ acts over $h^{-2/3}$ wavelengths and produces a phase change of order one. We make this precise with waves.
We replace the faces by equilateral triangles and use the six shortest reciprocal lattice vectors to build a function that almost solves a Helmholtz equation with a curvature potential.
The directions of its plane-wave components may vary from point to point, and the mesh cannot be compared directly with a single lattice: the edge error is controlled only on average, and isolated defects and slow rotations of the mesh cost little of it. Transport of the fourth power of a local Fourier transform and the sixfold symmetry recover a single set of directions on a disk. Three alternate waves then have phase increments whose product must be one, while curvature forces it to differ from one.

\section{Comparison at fixed separation}\label{sec:local}

Let $Q_x(r)$ be the largest size of an $h$-separated subset of $B(x,r)$, with distances taken in the ambient surface.

\begin{lemma}\label{lem:model}
On a model of curvature $\kappa$, with $\kappa$ in a bounded interval, and for $2h\le r\le r_0$ with $r_0$ small, at any model point $o$,
\begin{equation}\label{eq:model}
 1-\frac{bh^2 Q_o(r)}{|B(o,r)|}=F_h(\kappa)+O(h/r).
\end{equation}
\end{lemma}

The proof of Theorem~\ref{thm:local} compares a disk on $M$ with a disk of the same radius on the model of curvature $K(x)$. In matched normal coordinates the two metrics agree to second order, so a dilation by $1+O(r^3)$ expands distances in either direction; this costs only an annulus of relative width $O(r^3)$ and needs no continuity of the counts. Smooth tests then follow by averaging over disks of radius $h^{1/4}$, where a second averaging of the Laplacian removes the bias of order $r^2$.
In that step let $T_r$ be the adjoint disk average and $X$ a maximum packing. The preliminary bound $Z_X=O_M(r^2)$ gives $\int_M T_r(\Delta f)\dd\mu_X=\int_M(\Delta f)Z_X(\cdot,r)\dd A=O_{M,f}(r^2)$. Since $T_r(\Delta f)=\Delta f+O_{M,f}(r)$ and $\mu_X$ has bounded total variation, $\int_M\Delta f\dd\mu_X=O_{M,f}(r)$.
Appendix~\ref{app:tests} gives the proofs of Lemma~\ref{lem:model} and Theorem~\ref{thm:local}.

\section{Packing and edge lengths}\label{sec:mesh}

In a geodesic triangulation we require each face to be the small triangular disk bounded by minimizing segments in a convex normal chart.
Fix $0<q<Q$. We require $q\le\ell_e/h\le Q$ for each edge length $\ell_e$ and $q\le\alpha\le\pi-q$ for each interior face angle $\alpha$.
The absolute relative error of a face is $e_T=\sum_{e\subset\partial T}|\ell_e/h-1|$.

\begin{theorem}\label{thm:mesh}
On a surface of curvature $\sigma=\pm1$, suppose that a geodesic triangulation satisfying the bounds above with parameters $q,Q$ covers a neighborhood of the disk $B(x,20h^{1/3})$ in a normal chart.
For sufficiently small $h>0$, with threshold and $c>0$ depending only on $q,Q$,
\begin{equation}\label{eq:mesh}
 \sum_{T\cap B(x,20h^{1/3})\ne\varnothing}e_T\ge c h^{-2/3}.
\end{equation}
\end{theorem}

The smallness of $h$ is needed: at one fixed spacing the regular hyperbolic tiling by equilateral triangles, seven at each vertex, has no edge error at all.
Proposition~\ref{prop:mesh} in Appendix~\ref{app:variable} gives the corresponding estimate in open sets on surfaces of variable curvature.
The following lemma is a form of Zhang's area-surplus estimate~\cite[Section~10.2]{Zhang} on the two models. Appendix~\ref{app:cells} gives a proof along the same lines, by comparison with tangent polygons in the Voronoi cells, using exact projective coordinates on the models.

\begin{lemma}\label{lem:cells}
On $M=M_\pm$, with $A=A_\pm$, let $X$ be a maximum packing at small spacing $h$. After a perturbation by less than $h^3$ on the hyperbolic model, $X$ is the vertex set of a geodesic triangulation with the shape bounds above for fixed $q,Q$, and with $e_T(s)$ the relative error at spacing $s=h+O(h^3)$,
\begin{equation}\label{eq:cells}
 A-bh^2 P_M(h)\ge c s^2\sum_T e_T(s)-O(h^2).
\end{equation}
\end{lemma}

We now prove Theorem~\ref{thm:order}, using Theorem~\ref{thm:mesh}, which is proved in Section~\ref{sec:waves}.

\begin{proof}[Proof of Theorem~\ref{thm:order}]
On each fixed model, integrating~\eqref{eq:mesh} over centers $x$ gives $\sum_T e_T\gtrsim h^{-4/3}$, since each face is counted over area $O(h^{2/3})$.
Lemma~\ref{lem:cells} then gives the lower bound on both models.

For the upper bound, partition either surface into cells of diameter $O(L)$ and total boundary length $O(1/L)$ by coordinate grids in finitely many fixed pieces with piecewise smooth boundaries.
Discard strips of width $h$ along the boundaries. In each cell use normal coordinates and a triangular lattice of spacing $h(1+C L^2)$, choosing a translate with at least the mean count, the planar area divided by the lattice covolume.
Distances and areas change by relative $O(L^2)$, and sites in distinct cells are separated. Taking $L=h^{1/3}$ gives loss $O(L^2+h/L)=O(h^{2/3})$. Zhang's upper bound~\cite[Corollary~7.2]{Zhang} comes from a normal-chart construction of the same kind.

Now~\eqref{eq:smooth} with $f=1$ gives the counting estimate on $M$ for $K\not\equiv0$, since $F_h(K)\asymp h^{2/3}|K|^{1/3}$ wherever $K\ne0$.
For $d=d_N(M)$, use $P_M(d)\ge N$ in the lower bound and $P_M(h)<N$ for $h>d$ in the upper bound, letting $h\downarrow d$. Thus $A-bNd^2\asymp_M d^{2/3}$, whence $d\asymp_M N^{-1/2}$, and the spacing estimate follows by factoring the difference of squares.
On the sphere $P_{\rm chord}(r)=P_{\Sph}(2\arcsin(r/2))$, changing the area normalization by $O(r^2)$ and spacing by $O(d^3)$.
\end{proof}

\section{Three waves on a curved disk}\label{sec:waves}

Suppose that Theorem~\ref{thm:mesh} fails for some $q,Q$. Then there are $h\downarrow0$ and triangulations as in the theorem whose sums in~\eqref{eq:mesh} are $o(h^{-2/3})$; we derive a contradiction.
Put $L=h^{1/3}$ and $\eps=h/L=L^2$.
Write $B_s$ for the Euclidean disk of radius $s$ about zero.
In conformal coordinates $y$ centered at $x$ the metric divided by $L^2$ is $\lambda^2 I$, where
\[
 \lambda(y)=(1+\sigma\eps |y|^2/4)^{-1}.
\]
The disk $B_{12}$ lies inside the prescribed patch for small $h$, and
$\sum_{T\cap B_{12}\ne\varnothing}e_T=o(\eps^{-1})$.

\paragraph{The equilateral metric.}
Replace every face by an equilateral triangle of side $\eps$, as in~\cite[Sections~4.3 and~6]{Zhang}.
Let $\Lam$ be the unit triangular lattice and $P_*$ the six shortest nonzero vectors in its reciprocal lattice $\{p:p\cdot\Lam\subset2\pi\mathbb Z\}$. They have length $k=4\pi/\sqrt3$.
On each new triangle in $\eps\Lam$ use the function
\[
 U(w/\eps),\qquad U(w)=\sum_{p\in P_*}e^{ip\cdot w}.
\]
Hexagonal symmetry and periodicity make this independent of placement.
Each face is mapped to its new triangle by the affine map in the projective coordinates $z(y)=y/(1-\sigma\eps|y|^2/4)$, in which geodesics are straight. These maps agree on common sides up to the placement, so composing them with $U(\cdot/\eps)$ defines a function $u$ on $B_{10}$, the pullback in the next lemma.
In that lemma $f$ is a complex-valued function, $F$ is a complex vector field, $\|\cdot\|_1$ is the norm of $L^1(B_{10})$, and $B(y,\rho)$ is a Euclidean disk in the $y$-chart. An alternate triple of $P_y$ consists of three of its vectors at mutual angles $2\pi/3$.

\begin{lemma}\label{lem:wave}
Under the assumptions above, along the sequence $h\to0$, the pullback $u$ of this function to $B_{10}$ is uniformly bounded and obeys
\begin{equation}\label{eq:forced}
 (-\eps^2\Delta-k^2)u=\eps V u+\eps f+\eps^2\operatorname{div}F,\qquad
 V(y)=-\sigma k^2|y|^2/2,\qquad \|f\|_1+\|F\|_1=o(1)
\end{equation}
in distributions. Moreover there is $\rho\to0$ with $\eps/\rho^2\to0$ such that for $y\in B_9$ outside a set of area $o(1)$,
\begin{equation}\label{eq:fit}
 \rho^{-2}\int_{B(y,\rho)}
 \left|u(z)-\sum_{p\in P_y} b_p e^{ip\cdot z/\eps}\right|\dd z=o(1)
\end{equation}
uniformly. Here $P_y$ is a rotation of $P_*$ and the $b_p$ are unit complex numbers whose product on either alternate triple is one.
\end{lemma}

Appendix~\ref{app:development} proves Lemma~\ref{lem:wave} by developing the flat metric on disks with small total error.

\begin{proof}[Proof of Theorem~\ref{thm:mesh}]
Suppose that the theorem fails, and keep the sequence $h\to0$ and the notation fixed at the start of this section. Lemma~\ref{lem:wave} applies to this sequence.

\paragraph{Recovering the directions.}
Choose a nonnegative radial $\chi\in C^\infty_c(B_1)$ of integral one. Put $\chi_\rho(z)=\rho^{-2}\chi(z/\rho)$, $\delta=\eps/\rho$, $\mathcal A=\{p:k/2<|p|<2k\}$ and
\[
 A(y,p)=\int \chi_\rho(z-y)e^{-ip\cdot z/\eps}u(z)\dd z,\qquad
 D=|A|^4,\qquad dm(p)=\delta^{-2}\dd p.
\]
Uniformly in $y\in B_9$ we have $\sup_p|A|\le C$ and $\int |A|^2\dd m\le C$ by Plancherel.
Testing~\eqref{eq:forced} against $z\mapsto\chi_\rho(z-y)e^{-ip\cdot z/\eps}$ gives
\begin{equation}\label{eq:transport}
 -2ip\cdot\nabla_y A+\left((|p|^2-k^2)/\eps-V(y)\right)A=E,\qquad
 \int_{B_9}\sup_{p\in\mathcal A}|E(y,p)|\dd y=o(1).
\end{equation}
Indeed $\eps\Delta_y A$ costs $O(\eps/\rho^2)$ and freezing $V$ costs $O(\rho)$. The other terms cost $O(\|f\|_1+(2k+\eps/\rho)\|F\|_1)$ by integration by parts.
Since the coefficient of $A$ is real, $|p\cdot\nabla_y D|\le2|A|^3|E|$. Here $\int|A|^3\dd m\le\sup_p|A|\int|A|^2\dd m\le C$ uniformly in $y$, so integrating first in $p$ and then using the bound on $E$ gives
\begin{equation}\label{eq:motion}
 \int_{B_9\times\mathcal A}|p\cdot\nabla_y D|\dd y\dd m=o(1).
\end{equation}

Put $H=|\widehat\chi|^4$ with $\widehat\chi(\xi)=\int e^{-i\xi\cdot z}\chi(z)\dd z$. At each $y$ outside the exceptional set of Lemma~\ref{lem:wave},
\begin{equation}\label{eq:peaks}
 D(y,p)=\sum_{q\in P_y} H((p-q)/\delta)+o_{L^1(dm)}(1).
\end{equation}
Indeed~\eqref{eq:fit} changes $A$ by $o(1)$ uniformly in $p$, and by $o(1)$ in $L^2(dm)$ by boundedness and Plancherel.
Each fitted term contributes
$b_q e^{i(q-p)\cdot y/\eps}\widehat\chi((p-q)/\delta)$.
Products of distinct profiles have vanishing $L^1(dm)$ norm by rapid decay and fixed separation. All errors are uniform. We compare $D$ directly, so no measurable choice of the fits is needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.06,>=stealth,font=\small]
\begin{scope}[xshift=-33mm]
\draw[black!40] (0:1.2) \foreach \a in {60,120,...,360} {-- (\a:1.2)};
\foreach \a in {60,180,300} {\draw[black!30] (0,0)--(\a:1.2);\fill[black!45] (\a:1.2) circle (1.6pt);}
\foreach \a/\j in {0/1,120/2,240/3} {
\draw[->,blue,thick] (0,0)--(\a:1.2);
\fill[blue] (\a:1.2) circle (1.5pt);
\node at (\a:1.55) {$p_{\j}$};}
\fill (0,0) circle (1.1pt);
\end{scope}
\begin{scope}[xshift=29mm]
\coordinate (P) at (1.35,0);
\coordinate (Q) at (60:1.35);
\fill[blue!6] (-1.35,0) ++(240:1.35) -- ++(2.7,0) -- ++(60:2.7) -- ++(-2.7,0) -- cycle;
\draw[black!42] (-1.35,0) ++(240:1.35) -- ++(2.7,0) -- ++(60:2.7) -- ++(-2.7,0) -- cycle;
\draw[blue!80, dashed] (0,0) circle (.45);
\draw[->,blue,thick] (0,0)--(P) node[right=2pt] {$p/k$};
\draw[->,blue,thick] (0,0)--(Q) node[above=2pt] {$Jp/k$};
\fill (0,0) circle (1.1pt);
\end{scope}
\end{tikzpicture}
\caption{Three alternate vectors sum to zero (left). A rotation $J$ through $\pi/3$ supplies a second transport direction (right). The parallelogram for $|p|=k$ contains $B_{1/3}$ (dashed).}
\label{fig:triad}
\end{figure}

Let $J$ rotate by $\pi/3$. By~\eqref{eq:peaks}, radiality and the uniform bound on $\int D\dd m$,
\[
 \int_{B_9\times\mathcal A}|D(y,Jp)-D(y,p)|\dd y\dd m=o(1).
\]
By~\eqref{eq:motion}, translation of $y$ by $sp/k$ changes $D$ by $o(1)$ in $L^1(B_7\times\mathcal A,dy\dd m)$ uniformly for $|s|\le1$. The same holds for translation by $sJp/k$. Indeed the rotation estimate, applied at $y$ and at $y+sJp/k$, replaces $D(\cdot,p)$ by $D(\cdot,Jp)$ at both points, and the change of variables $p\mapsto Jp$, which preserves $\mathcal A$ and $dm$, reduces the claim to the previous one.
These translations preserve $dy\dd m$ and have length at most two. Hence for $|s|,|t|\le1$,
\[
 \int_{B_4\times\mathcal A}|D(y+(sp+tJp)/k,p)-D(y,p)|\dd y\dd m=o(1).
\]
For fixed $p$ the parameter square maps onto a parallelogram with inradius $(|p|/k)\sin(\pi/3)>1/3$ and Jacobian $(|p|/k)^2\sin(\pi/3)$ (Figure~\ref{fig:triad}). Averaging in $s,t$ therefore gives
\[
 \int_{B_{1/8}^2}\int_{\mathcal A}
 |D(y',p)-D(y,p)|\dd m\dd y\dd y'=o(1).
\]
Choose a non-exceptional $y'$ with comparison integral $o(1)$ over $y,p$, and put $P=P_{y'}$.
Outside a further set of $y$ of vanishing area the inner $p$-integral is uniformly $o(1)$.
There $P_y$ matches $P$ to within $o(\delta)$. Indeed, on rescaling by $\delta$ about any peak, another peak must occur at bounded distance since $H$ has positive mass near zero.
Any nonzero subsequential limit of its displacement would make $H$ invariant under a nonzero translation, by~\eqref{eq:peaks} on every fixed rescaled disk. This is impossible for a nonzero integrable function.

\paragraph{The phases.}
Take alternate vectors $p_j=k v_j$ of $P$ and set $A_j(y)=A(y,p_j)$ for $1\le j\le3$.
For the matching vectors $q_j\in P_y$,
\[
 A_j(y)=b_{q_j}\exp\big(i(q_j-p_j)\cdot y/\eps\big)+o(1)
\]
since $\widehat\chi(0)=1$. The exponent need not be small. It cancels in the product since both triples sum to zero.
Thus on $B_{1/8}$ we have $|A_j|\to1$ and $A_1 A_2 A_3\to1$ in $L^1$.
By~\eqref{eq:transport},
\[
 \partial_{v_j} A_j=-i\sigma(k/4)|y|^2 A_j+o_{L^1}(1).
\]
Conjugating all amplitudes if $\sigma=-1$, we may take $\sigma=1$.

Choose $0<t<1/64$ with $0<3kt^3/4<\pi$ and define
$\mathcal D_j a(y)=a(y+t v_j)\overline{a(y)}$.
Integration along the line with a unit-modulus integrating factor gives, on $B_{1/8-t}$,
\begin{equation}\label{eq:phase}
 \mathcal D_j A_j(y)=
 \exp\left(-\frac{ik}4\int_0^t|y+s v_j|^2\dd s\right)+o_{L^1}(1).
\end{equation}
By Fubini the integrated error costs at most $t$ times its norm, and $|A_j|^2\to1$ in $L^1$.
The operators commute, distribute over products and preserve vanishing $L^1$ errors for bounded functions on successively smaller disks.
Applying all three to $A_1 A_2 A_3$ on $B_{1/16}$ gives a limit of one.
On each factor apply $\mathcal D_j$ first. For $\{j,m,n\}=\{1,2,3\}$ the two remaining multiplicative differences act on the phase in~\eqref{eq:phase} through the second difference of $t|y|^2+t^2v_j\cdot y+t^3/3$ in the directions $v_m,v_n$, which is $2t^3 v_m\cdot v_n=-t^3$.
The product therefore tends to $\exp(3ikt^3/4)\ne1$. This contradiction proves the theorem.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

Theorems~\ref{thm:order}, \ref{thm:local} and~\ref{thm:mesh}, Lemmas~\ref{lem:model}, \ref{lem:cells} and~\ref{lem:wave} and the results in the appendices are proved by hand and not machine-checked. The proofs are given in full in this paper, using as inputs the theorem of Bulavka, Nevo and Peled quoted in Appendix~\ref{app:cells} and the theorem of Thue~\cite{Thue} and Fejes T\'oth~\cite{Fejes40} that the triangular lattice gives the densest packing of equal disks in the plane. Three steps are also checked in Lean~4 with Mathlib, in the form of the following lemmas.

\begin{lemma}[\texttt{CrystalTriad.noThreeWaves}]\label{lem:phase}
Let $V$ be a finite-dimensional real inner product space with a translation-invariant, locally finite Borel measure that is positive on nonempty open sets. Let $v_1,v_2,v_3\in V$ be unit vectors with pairwise inner products $-1/2$, and let $t\ge0$, $K$ and $R>3t$ be real numbers with $0<3Kt^3<\pi$. There are no sequences of functions $A_{j,n}:V\to\mathbb C$ and continuous $E_{j,n}:V\to\mathbb C$, $1\le j\le3$, such that
\[
 \frac{d}{ds}A_{j,n}(x+sv_j)=E_{j,n}(x+sv_j)-iK|x+sv_j|^2A_{j,n}(x+sv_j)\qquad(x\in V,\ s\in\R),
\]
the integrals of $|E_{j,n}|$ over the ball of radius $R+t$ about zero tend to zero, and $|A_{j,n}|^2\to1$ and $A_{1,n}A_{2,n}A_{3,n}\to1$ in measure on the ball of radius $R$.
\end{lemma}

This is the final phase contradiction of Section~\ref{sec:waves}. To apply it, rotate the recovered triples to a fixed frame, take $K=k/4$ and $R=1/8-t$, and extend the smooth amplitudes by cutoffs outside $B_{1/8}$.

\begin{lemma}[\texttt{PackingOrder.spacing}]\label{lem:spacing}
Let $a,b,c,C,r>0$, $P:\R\to\mathbb N$ and $D:\mathbb N\to\R$. Suppose that $cx^2\le ba^6-bx^6P(x^3)\le Cx^2$ for $0<x<r$ and that, for all large $N$ and every $h>0$, $N\le P(h)$ if and only if $h\le D(N)$. Then there are $c',C'>0$ with $c'N^{-5/6}\le a^3N^{-1/2}-D(N)\le C'N^{-5/6}$ for all large $N$.
\end{lemma}

With $h=x^3$, $A=ba^6$ and $D(N)=d_N$ this converts the two-sided count estimate in~\eqref{eq:order} into the spacing estimate. The count $P$ is allowed to jump.

\begin{lemma}[\texttt{PackingRows.rows}]\label{lem:rows}
The seven patterns listed in Appendix~\ref{app:rows} satisfy all the integer inequalities stated there. Each period $m$ divides $420$, and the identity $\kappa_+=341179/840000$ in the form $341179+\sum_i(t_{i+1}-t_i)(420/m_i)k_i=420000$, with $t_8=1000$, holds.
\end{lemma}

The geometric estimates, the Fourier and transport arguments, the recovery of a common set of directions and the fit from mesh geometry are not formalized.
The \href{https://github.com/6/clank-lab/tree/tammes-deficit-v1/results/tammes-deficit}{accompanying files} contain the Lean development and a short exact-arithmetic script that rechecks Appendix~\ref{app:rows}, the value of $\kappa_+$, Figure~\ref{fig:replacements} and the printed decimal bounds against the source of this paper. In their \texttt{lean} folder, \texttt{lake exe cache get} followed by \texttt{lake build} checks the three lemmas, and \texttt{python3 -I checks/check\_paper.py} runs the script.

\clearpage
\begin{appendices}
\section{Proof of Theorem~\ref{thm:local}}\label{app:tests}

\begin{proof}[Proof of Lemma~\ref{lem:model}]
An annulus of radius comparable to $r$ and width $w\le r$ contains $O(r(w+h)/h^2)$ sites of an $h$-separated set, by placing disjoint open balls of radius $h/2$ about them.
In a maximum packing, replacing the sites in $B(x,r)$ by a packing in $B(x,r-h)$ cannot increase the total. Removing the outer strip from a packing for $Q_x(r)$ therefore gives
\begin{equation}\label{eq:replace}
 Q_x(r)-O(r/h)\le \#(X\cap B(x,r))\le Q_x(r)
\end{equation}
for every maximum packing $X$, on any surface.
All estimates are uniform on $M$ and on the rescaled models for bounded curvatures, taking $r_0$ small. The models have a uniform positive injectivity radius.
On a model of curvature $\kappa$ the small disks are isometric and have the same packing count. Averaging the site count of a maximum packing over disk centers gives the total count times the disk's area fraction, and~\eqref{eq:replace} gives~\eqref{eq:model}.
At $\kappa=0$ use a fixed flat torus. Its deficit is $O(h)$ by the planar packing theorem of Thue~\cite{Thue} and Fejes T\'oth~\cite{Fejes40} on the periodic lift and a triangular array cut off a distance $h$ from the boundary of a fundamental parallelogram.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
We first compare disks to prove~\eqref{eq:windows}.
Identify normal coordinates at $x$ and at $o$ for $\kappa=K(x)$. On the coordinate disk of radius $4r$ the metrics differ by $O_M(r^3)$, since curvature determines the quadratic term. Both are $I+O_M(r^2)$ with derivatives $O_M(r)$.
In either direction the dilation $z\mapsto(1+\delta)z$, $\delta=C_M r^3$, expands lengths for $C_M$ large. Indeed, before applying its differential the metric error is $O_M(r^3+\delta r^2)$.
It expands distances on the radius-$r$ disk as well, since a minimizing segment between the images stays within $2(1+\delta)r$ of the center and can be pulled back.
Consequently
\[
 Q_x(r)\le Q_o((1+\delta)r)\le Q_o(r)+O_M(r(h+\delta r)/h^2).
\]
Interchanging the disks gives the reverse estimate. Their relative area difference is $O_M(r^3)$ and both counts are $O_M(r^2/h^2)$. This proves~\eqref{eq:windows} by~\eqref{eq:replace} and~\eqref{eq:model}. The upper bound on the count alone gives the one-sided assertion for arbitrary $h$-separated sets.

\paragraph{Smooth tests.}
For the smooth formula we average at $r=h^{1/4}$, so $h/r=r^3$. The second-order averaging error, of size $r^2$, would exceed the loss. Averaging the Laplacian once more reduces that error to $O_{M,f}(r^3)$, as follows.
For $X$ of maximum cardinality we first need only $Z_X=O_M(r^2)$. Indeed the comparison above with a flat disk works with metric error and dilation of order $r^2$ when the central curvatures differ.

\paragraph{The averaging error.}
The adjoint disk average $T_r$ satisfies the identity on the right by Fubini.
\[
 T_r f(y)=\int_{B(y,r)}\frac{f(x)}{|B(x,r)|}\dd A(x),\qquad
 \int_M T_r f\dd\mu_X=\int_M f Z_X(\cdot,r)\dd A.
\]
In normal coordinates at $y$, with $\Delta$ the sum of second derivatives there,
\begin{equation}\label{eq:taylor}
 T_r f(y)=f(y)+\frac{r^2}8\Delta f(y)+O_{M,f}(r^3),
 \qquad T_r(\Delta f)=\Delta f+O_{M,f}(r).
\end{equation}
Indeed $|B(x,r)|=\pi r^2(1-K(x)r^2/12+O_M(r^3))$. Replacing $x$ by $y$ in this denominator costs $O_{M,f}(r^3)$ after integration. The constant term now averages exactly. The linear part has zero Euclidean average and the volume density is $1+O_M(r^2)$. Each squared coordinate has Euclidean mean $r^2/4$, and $\Delta f$ is Lipschitz.

For a maximum packing $Y$, bounded total variation and the second expansion give $\int_M\Delta f\dd\mu_Y=O_{M,f}(r)$.
The first expansion now yields $\int_M f\dd\mu_Y=\int_M f Z_Y\dd A+O_{M,f}(r^3)$, proving~\eqref{eq:smooth} for $Y$.

For arbitrary $X$, put $\nu=\mu_X-\mu_Y$ and $W=Z_X-Z_Y$. The replacement bound gives $W\ge-C_M h/r$. Since $T_r1=1+O_M(r^3)$ and $\|\nu\|_{\rm TV}=O_M(1)$ by separation,
\[
 \int_M W\dd A=bh^2m+O_M(r^3),\qquad
 \|W\|_{L^1}=O_M(h^2m+r^3).
\]
Applying~\eqref{eq:taylor} to $\nu$ gives first $\int_M\Delta f\dd\nu=O_{M,f}(r+h^2m)$ and then $\int_M f\dd\nu=O_{M,f}(r^3+h^2m)$. This proves~\eqref{eq:smooth} even if the sites have been redistributed.

\paragraph{Jumps at optimal spacings.}
At $h=d_N(M)$ start with $P_M(h)$ sites. Partition $M$ into finitely many pieces by assigning each point to the first disk containing it in a finite cover by small transverse normal disks. Remove sites within $2h$ of their boundaries, at a cost of $O_M(h^{-1})$.
Within each piece a sufficiently small dilation about its chart center strictly increases distances. As in the comparison of disks, for dilation factor $1+\delta$ the metric variation before applying the differential is $O_M(\delta r_{\rm chart}^2)$ on the enlarged chart.
Choose $\delta>0$ so that displacements are below $h/4$. A path between different pieces must cross a boundary, so different pieces still have separation greater than $h$. If $N$ sites remained, this would contradict the definition of $d_N(M)$. Hence fewer than $N$ sites remain, proving $P_M(h)-N=O_M(h^{-1})$.
\end{proof}

\section{Delaunay triangulations and Voronoi cells}\label{app:cells}

We use Leibon's surface Delaunay theorem~\cite{Leibon} in the form stated by Bulavka, Nevo and Peled.
For a closed connected Riemannian surface $S$ put $r_{\rm Del}(S)=\min\{r_{\rm inj}(S)/6,\,r_{\rm scv}(S)\}$, the smaller of one sixth of the injectivity radius and the strong convexity radius. A finite set $P\subset S$ is locally in general position if no point of $P$ lies on the minimizing geodesic between two others at distance less than $r_{\rm Del}(S)$ and no four points of $P$ lie on the boundary of a ball of radius less than $r_{\rm Del}(S)$; it is $\rho$-dense if every ball of radius at least $\rho$ contains a point of $P$.

\begin{theorem}[{\cite[Theorem~2.8]{BNP}}]\label{thm:bnp}
Let $S$ be a closed connected Riemannian surface and $\rho\le r_{\rm Del}(S)$. If $P\subseteq S$ is a $\rho$-dense finite subset locally in general position, then the Delaunay complex of $P$ is a geodesically embedded triangulation of $S$.
\end{theorem}

\begin{proof}[Proof of Lemma~\ref{lem:cells}]
In a maximum packing at spacing $h$, the open $h$-disks cover the model, since otherwise one could insert a site.

\paragraph{The sphere.}
Take $s=h$. Radially project the boundary of the convex hull, triangulating each polygonal face by arbitrary noncrossing diagonals. The covering property puts the origin in the interior. Each supporting plane cuts out an empty cap of radius at most $h$.
Each chord triangle has circumradius at most $\sin h$ and sides at least $2\sin(h/2)$. By the sine rule its angles are bounded away from zero and $\pi$. Radial projection distorts lengths by a factor $1+O(h^2)$ in every direction. This gives the required shape bounds with $h\le\ell_e\le2h$.
The edges before subdivision join Voronoi neighbors, since a supporting plane with outward normal $u$ touches exactly the sites nearest $u$.

\paragraph{The hyperbolic surface.}
Perturb the sites by less than $h^3$ into local general position. The new separation is at least $s=h-2h^3$ and the covering radius at most $h+h^3$.
The forbidden coincidences have measure zero in local charts, and the perturbed set is $\rho$-dense with $\rho=h+2h^3<r_{\rm Del}(M_-)$ for small $h$. Theorem~\ref{thm:bnp} therefore gives a geodesic triangulation with the perturbed sites as vertices.
Each face has an empty circumdisk of radius less than $\rho$.
In normal coordinates at its center the Euclidean circumradius has the same bound up to a factor $1+O(h^2)$ and the chord lengths are at least $s(1-O(h^2))$.
The sine rule gives the shape bounds, since the metric differs from the Euclidean one by $O(h^2)$ and a geodesic edge direction differs from its chord direction by $O(h^2)$ by the geodesic equation. All edges join Voronoi neighbors.

\paragraph{Area excess.}
Use central projection to the tangent plane at each site for the sphere and Klein coordinates centered there for the hyperbolic surface, dividing lengths by $s$. In both cases the Voronoi cell becomes a convex polygon in a fixed disk. Its supporting lines are bisectors perpendicular to radial segments at the geodesic midpoints. For distances $\ell_j$ to its $m$ neighbors, the support distances are
\[
 r_j=\tan(\ell_j/2)/s\quad\text{or}\quad r_j=\tanh(\ell_j/2)/s,
\]
respectively. The scaled area Jacobian is $1+O(s^2)$, and $m$ and $\ell_j/s$ are bounded by separation and covering.
On the hyperbolic model enlarge the polygon by a factor $1+Cs^2$, so in either case $r_j\ge\ell_j/(2s)$ after this adjustment. The planar area $a$ then differs from the original cell area divided by $s^2$ by $O(s^2)$.

Move every support in to distance $1/2$. With angles $\alpha_j\in(0,\pi)$ between successive outward normals, the new area is
\[
 \tfrac14\sum_j\tan(\alpha_j/2)\ge g(m),\qquad g(v)=\tfrac v4\tan(\pi/v).
\]
The function $g$ is strictly convex and decreasing for $v\ge3$, with $g(6)=b$. We claim
\begin{equation}\label{eq:polygon}
 a-b-g'(6)(m-6)\ge c\sum_j(\ell_j/s-1).
\end{equation}
For $m\ne6$, strict convexity and the finite range of $m$ give a fixed positive surplus, while the sum is bounded. For $m=6$ strict convexity of the tangent gives a uniform excess outside a fixed neighborhood of equal angles. Near equal angles a fixed middle portion of each side of the tangent polygon has positive uniform clearance from the other five lines. Moving one support back out gains at least $c\min(r_j-1/2,c_0)$ in area, which controls $\ell_j/s-1$ since the latter is bounded. Take the maximum of these six estimates.

Let $D$ be the number of added diagonals, zero in the hyperbolic case.
Euler's formula gives $\sum(6-m)=6\chi(M)+2D$, where $\chi(M)$ is the Euler characteristic.
Summing~\eqref{eq:polygon}, the linear terms contribute $-g'(6)(6\chi(M)+2D)$ to the lower bound for $\sum a-bP_M(h)$, where $-g'(6)>0$. Each diagonal has relative excess at most one, so the positive multiple of $D$ covers both incidences after decreasing $c$. On the hyperbolic model $\chi(M_-)<0$, but this term is a fixed constant.
Every other edge is counted twice both in~\eqref{eq:polygon} and in the face sum.
Summing, multiplying by $s^2$ and using $P_M(h)=O(h^{-2})$ and $(h^2-s^2)P_M(h)=O(h^2)$ proves~\eqref{eq:cells}.
\end{proof}

\section{The wave on the triangulation}\label{app:development}

\begin{proof}[Proof of Lemma~\ref{lem:wave}]
We work under the contradiction hypothesis of Section~\ref{sec:waves}.
The conformal coordinates there come from stereographic projection or the Poincar\'e disk. The physical radius for $B_{12}$ is $2\arctan(6L)$ or $2\operatorname{arctanh}(6L)$, respectively, both below $20L$ for small $h$.
All triangles meeting this disk lie inside the patch and have diameter comparable to $\eps$ in the chart.

\paragraph{Straightening the edges.}
In the coordinates
\[
 z(y)=\frac{y}{1-\sigma\eps |y|^2/4}
\]
geodesics are straight. These are central or Klein coordinates with the same differential at zero.
On each triangle take an orientation-preserving affine map of its $z$-image to an equilateral triangle of side $\eps$ in the mesh $\eps\Lam$, where $\Lam$ is the triangular lattice of shortest length one. Compose it with $z$ and call the result $\Phi_T$. On a common side the parameters agree after placing the two equilateral triangles on opposite sides of the same edge. Changes of placement are translations by $\eps\Lam$ and rotations through multiples of $\pi/3$.

Write $M_T=D\Phi_T$ and $g=M_T^\top M_T$ in each triangle. Uniformly on each, including one-sided traces, we have
\begin{equation}\label{eq:metric}
   \|M_T\|+\|M_T^{-1}\|\le C,\qquad
   \|DM_T\|\le C\eps,\qquad
   |g-\lambda^2 I|\le C(e_T+\eps^2).
\end{equation}
Indeed the metric in $z$ coordinates is uniformly elliptic with derivatives $O(\eps)$ on this fixed chart. Freezing it anywhere on a triangle changes the three squared lengths by $O(\eps^4)$, since its diameter is $O(\eps)$. The frozen lengths are taken on straight segments. The equilateral squared lengths are all $\eps^2$. Hence the Gram matrices on two sides at a vertex differ by $O(\eps^2 e_T+\eps^4)$ by polarization. The inverse edge basis has norm $O(\eps^{-1})$, giving the last estimate after pulling back to $y$. The first two follow from shape regularity and $D^2z=O(\eps)$. In particular
\[
           \int_{B_{10}} |g-\lambda^2 I|\dd y=o(\eps).
\]

Define $u(y)=U(\Phi_T(y)/\eps)$. Invariance under the placement changes gives a continuous function with $|u|+\eps|\nabla u|\le C$. It satisfies the weak equation
\begin{equation}\label{eq:metricwave}
 -\eps^2\operatorname{div}(\sqrt{\det g}\,g^{-1}\nabla u)
             = k^2\sqrt{\det g}\,u .
\end{equation}
To see this integrate by parts in the flat equilateral triangles. The normal derivatives cancel across each side by using adjacent placements in the same lattice. There are no vertex terms.

Now $\sqrt{\det(\lambda^2 I)}\,(\lambda^2 I)^{-1}=I$ and
$\lambda^2=1-\sigma\eps|y|^2/2+O(\eps^2)$. Equation~\eqref{eq:metricwave} gives~\eqref{eq:forced} with
\[
 f=k^2\eps^{-1}(\sqrt{\det g}-1+\sigma\eps |y|^2/2)u,
 \qquad F=(\sqrt{\det g}\,g^{-1}-I)\nabla u.
\]
Their $L^1$ norms tend to zero by~\eqref{eq:metric} and uniform ellipticity.

\paragraph{Flat pieces.}
For $S=\sum_{T\cap B_{12}\ne\varnothing}e_T=o(\eps^{-1})$ choose $\rho=\sqrt\eps\,(\eps(1+S))^{-1/4}$. Then $\rho\to0$, $\eps/\rho^2\to0$ and $\rho^2 S\to0$. By integration in $y$, for all centers in $B_9$ except a set of area $o(1)$,
\[
       E_y=\sum_{T\cap B(y,4\rho)\ne\varnothing} e_T=o(1)
\]
uniformly. Indeed each triangle is counted over area $O(\rho^2)$, and one may discard centers above the square root of the resulting integral bound.

At every vertex in $B(y,3\rho)$ all incident angles are $\pi/3+o(1)$, by the length hypothesis on this disk and the constant-curvature cosine rule. There are exactly six triangles around each such vertex. We can therefore choose the placements on $B(y,2\rho)$ consistently to give a single continuous map $\Phi$. To justify this, continue a placement across successive edges along a path avoiding vertices. A small loop about any interior vertex returns the initial placement after six steps. The loops around these punctures generate the fundamental group of the punctured disk, and the placement extends across the vertices by continuity.

On $B=B(y,\rho)$ write $H=D\Phi$. Along a common side the two traces of $H$ agree on the tangent vector. Each is within $C(e_T+\eps^2)$ of a positive rotation times the same $\lambda$ there, by~\eqref{eq:metric}. A planar rotation is determined, with Lipschitz dependence, by the image of a unit vector. The jump is thus bounded by $C(e_T+e_{T'}+\eps^2)$ for incident faces $T,T'$. It follows that
\[
       |DH|(B)\le C\eps E_y+C\eps\rho^2=o(\eps).
\]
Here $|DH|$ denotes total variation. Each edge has length $O(\eps)$, there are $O(\rho^2/\eps^2)$ triangles meeting $B$, and the smooth part is bounded by~\eqref{eq:metric}.

The disk Poincar\'e inequality and~\eqref{eq:metric} give
\[
  \frac1{|B|}\int_B |H(\xi)-\overline H|\dd\xi=o(\eps/\rho),
 \qquad
  \frac1{|B|}\int_B \operatorname{dist}(H(\xi),SO(2))\dd\xi
      \le C(\eps+\eps^2 E_y/\rho^2)=o(\eps/\rho).
\]
Here $\overline H$ is the mean. The first inequality also follows by smoothing on a slightly larger disk and using ordinary $L^1$ Poincar\'e. The triangle inequality puts $\overline H$ within $o(\eps/\rho)$ of a rotation $R$. Another application of Poincar\'e gives a translation $w$ with
\[
       \frac1{|B|}\int_B|\Phi(\xi)-R\xi-w|\dd\xi=o(\eps).
\]
Since $U$ is Lipschitz, this is precisely the approximation~\eqref{eq:fit} with $P_y=R^\top P_*$ and phases $\exp(ip\cdot w/\eps)$ for $p\in P_*$. The product condition follows by summing the three vectors.
\end{proof}

\section{Common limiting profiles}\label{app:profiles}

\begin{corollary}
\label{cor:common}From each sequence $h\downarrow0$ one can extract a subsequence on which
$h^{-2/3} F_h$ converges locally uniformly on $\R$ to a locally $1/3$-H\"older function $G$. Along this same subsequence every fixed smooth closed surface and every maximum-cardinality packing on it satisfy
\[
    h^{-2/3}\int_M f\dd\mu_X
       \longrightarrow \int_M f G(K)\dd A\qquad(f\in C^3(M)).
\]
The bounds $c|\kappa|^{1/3}\le G(\kappa)\le C|\kappa|^{1/3}$ hold on the whole real line. The family of possible limits over all sequences $h\downarrow0$ is invariant under $G(\kappa)\mapsto t^{-2/3}G(t^2\kappa)$ for each $t>0$.
\end{corollary}
\begin{proof}
On any bounded interval of curvatures the normal metrics of two model disks differ by $O(|\kappa-\kappa'|r^2)$. Indeed, at radius $t$ the angular metric coefficient divided by its flat value is
$(\sum_{j\ge0}(-\kappa)^j t^{2j}/(2j+1)!)^2$,
whose curvature derivative is $O(t^2)$, including at zero. In the comparison leading to~\eqref{eq:model} and~\eqref{eq:windows}, use these two metrics and the corresponding dilation. For $2h\le r\le r_0$ this gives
\[
 |F_h(\kappa)-F_h(\kappa')|\le C(h/r+|\kappa-\kappa'|r^2).
\]
At zero the flat torus error $O(h)$ is absorbed. For distinct curvatures choose $r=\min\{r_0,(h/|\kappa-\kappa'|)^{1/3}\}$. After division by $h^{2/3}$ the bound is $C(h^{1/3}+|\kappa-\kappa'|^{1/3})$. Extract a diagonal subsequence on the rationals using Theorem~\ref{thm:order}. Finite rational nets and this estimate give local uniform convergence, despite the jumps of the counts. The test identity follows from~\eqref{eq:smooth}. The scale invariance follows from $F_{th}(\kappa)=F_h(t^2\kappa)$ and using the rescaled sequence.
\end{proof}

\section{Staggered columns in geodesic strips}\label{app:strips}

Zhang's geodesic strips~\cite[Proposition~9.1]{Zhang} give upper bounds $\pi^{2/3}/4$ and $(\pi^2/2)^{1/3}/4$ on $\limsup_{h\downarrow0}h^{-2/3}D_\pm(h)$, respectively.
We change the spacings in the two lattice directions and align columns across each strip boundary. On the sphere we then replace three rows along selected parts of the boundary.
This gives the following upper bounds.

\begin{proposition}\label{prop:strips}
For $\sigma=\pm1$ put $g_+=(5\kappa_+^2/16)^{1/3}$ with $\kappa_+=341179/840000$ and $g_-=3^{1/3}/4$. Then
\begin{equation}\label{eq:stripbound}
 \limsup_{h\downarrow0} h^{-2/3}D_\sigma(h)\le g_\sigma.
\end{equation}
On the unit sphere this gives
\[
 \limsup_{N\to\infty} N^{5/6}
 \left(\sqrt{4\pi/(bN)}-d_N(\Sph)\right)
 \le \tfrac12 (4\pi/b)^{5/6}g_+=1.7289723\ldots .
\]
For $f\ge0$ in~\eqref{eq:test} one may take the upper bound
$g_+\int_{K>0}f K^{1/3}\dd A+g_-\int_{K<0}f|K|^{1/3}\dd A$.
\end{proposition}

\begin{proof}
Fix $a>0$ and put $r=a h^{1/3}$, $L=h^{1/6}$, $m=\lfloor L/r\rfloor$.
We work on $M_\sigma$ in Fermi coordinates $(x,v)$ along the geodesic $x=0$.
The metric is $dx^2+C_\sigma(x)^2dv^2$, where $C_+=\cos$ and $C_-=\cosh$.
Take the rectangle
\[
 \mathcal R=\{|x|<L,\ 0<v<2mr\}, \qquad B=|\mathcal R|\asymp L^2 .
\]
A packing of $Q$ sites in $\mathcal R$ gives
\begin{equation}\label{eq:rectangle}
 D_\sigma(h)\le 1-bh^2Q/B+O(h/L).
\end{equation}
Indeed some congruent rectangle contains at most $BP_{M_\sigma}(h)/A_\sigma$ sites of a maximum packing.
Choose the base point uniformly in area and the initial frame uniformly in angle. For any fixed site the probability of inclusion is $B/A_\sigma$. In polar coordinates about that site the radius has the same area density as in the model disk and the random frame gives a uniform angle, all below the injectivity radius.
Replace the old sites inside this rectangle by the new ones, trimming a boundary strip of width $2h$ at cost $O(L/h)$ sites by separation. This proves~\eqref{eq:rectangle}, also with an expected count in place of $Q$. Here $h/L=o(r^2)$.

\paragraph{Packing each strip.}
Split $\mathcal R$ into strips $|v-v_j|<r$, $v_j=(2j+1)r$, $0\le j<m$.
Along the central geodesic $v=v_j$ use Fermi coordinates $(u,y)$ with $u=x$ there and $y$ increasing toward larger $v$. The metric is $dy^2+C_\sigma(y)^2du^2$. The coordinate changes between these aligned frames have derivatives $I+O(L)$ by smoothness, so $y=(v-v_j)(1+O(L))$.
Choose the following parameters.
\[
\begin{array}{c|cccc}
 \sigma & d & p & C & D(y)\\ \hline
 +1 & b & 1 & 2r^2/9 & 3(y^2/2-C)_+\\
 -1 & 1/2 & 2b & 0 & -y^2/6
\end{array}
\qquad dp=b,\qquad d^2+(p/2)^2=1.
\]
Solve $Y(0)=0$, $Y'=1+D(Y)+r^3$ up to $|Y|=3r$. For independent uniform $U,V_0,\ldots,V_{m-1}$ in $[0,1)$, use the same $U$ for all strips and take
\begin{equation}\label{eq:columns}
 u_i=(i+U)dh(1+C),\qquad
 y=Y\big(hp(k+i/2+V_j)\big),\qquad i,k\in\mathbb Z,
\end{equation}
retaining the sites in the exact strip inside $\mathcal R$.

Before the deformations these are triangular arrays at spacing $h$. Nonneighbors are at distance at least $\sqrt3 h$, so uniform distortion $1+o(1)$ suffices for them.
For a diagonal neighbor the squared distance divided by $h^2$ is
\begin{equation}\label{eq:diagonal}
 1+2d^2(C-\sigma y^2/2)+2(p/2)^2(D(y)+r^3)+O(r^4+rh+h^2).
\end{equation}
To see this, freeze the metric on an $O(h)$ neighborhood containing the minimizing segment and the straight chord. Its variation is $O(rh+h^2)$, and the same error suffices for freezing $Y'$ since $D$ is $O(r)$-Lipschitz. Expand the two squares and $C_\sigma(y)^2=1-\sigma y^2+O(r^4)$.
The quadratic correction is nonnegative in the first row by the positive part and zero in the second. The $r^3$ term dominates the error.
The other neighbors have vertical separation at least $h$ on the sphere by $Y'\ge1$, or horizontal separation $h$ in the hyperbolic case where the metric dominates the Euclidean metric.

Average first in $V_j$ and then in $U$. By change of variables in~\eqref{eq:columns}, the expected count before deletions, multiplied by $bh^2$, has density with respect to area
\[
 \frac1{(1+C)(1+D(y)+r^3)C_\sigma(y)}
 =1-\big(C-\sigma y^2/2+D(y)\big)+O(r^3).
\]
Replacing $y$ by $v-v_j$ in the loss and averaging with Euclidean area changes its mean by $o(r^2)$. The mean loss is therefore $c_\sigma r^2+o(r^2)$, with
\[
 c_+=\int_0^1\!\big[2/9-t^2/2+3(t^2/2-2/9)_+\big]\dd t=\frac5{27},
 \qquad c_-=\int_0^1\!\frac{t^2}3\dd t=\frac19 .
\]

\paragraph{Across a strip boundary.}
Use Fermi coordinates $(s,w)$ along $v=v_j+r$, with $s=x$ there, strip $j$ at $w<0$ and strip $j+1$ at $w>0$.
Call these the lower and upper strips. Extend the columns slightly beyond the rectangle when locating the boundary.
Reflection in this geodesic exchanges the two Fermi systems by $(u,y)\mapsto(u,-y)$. Thus column $i$ meets the boundary at exactly the same $s_i$ in both strips because $U$ is common.
The derivative estimates give
\[
 s_{i+1}-s_i=(d+O(L))h,\qquad s=s_i+O(Lh)\quad (|w|\le2h)
\]
on column $i$. The seam heights $y_i^0$ in the coordinates of the lower strip satisfy $y_{i+1}^0-y_i^0=O(Lh)$.

For fixed $U$ put
\[
 z=p\left\{\frac{Y^{-1}(y_i^0)}{ph}-\frac i2-V_j\right\},
\]
where braces denote fractional part. This is uniform in $[0,p)$.
Almost surely no site lies on the boundary. In the extended column the last lower site has $-w/h=z+O(L)$.
In either adjacent column the phase is $z+p/2+O(L)$ modulo $p$.
Thus for a sufficiently large fixed $C_0$ its last lower site has $-w/h=z+p/2+O(L)$ if $z<p/2-C_0 L$, and $-w/h\ge z-p/2-O(L)$ otherwise, including the interval where the phase may wrap.

Set $\delta=L^{1/3}$. In column $i$ delete upper sites with
\begin{equation}\label{eq:deletion}
 0<w/h<T(z)+\delta,\qquad
 T(z)=
 \begin{cases}
 1-z & z<p/2-C_0L,\\
 p-z & \text{otherwise}.
 \end{cases}
\end{equation}
Figure~\ref{fig:seams} illustrates this rule. A cross-boundary pair at distance below $h$ must have both $|w|<h$. For equal indices the surviving vertical difference in units of $h$ is at least $1+\delta-O(L)$ since $p\ge1$. For adjacent indices it is at least $p/2+\delta-O(L)$, with horizontal difference at least $d-O(L)$.
For indices differing by at least two the respective lower bounds are $\delta$ and $2d-O(L)$.
The metric has length ratios $1+O(L)$ to the Euclidean one on this chart. Since $d^2+(p/2)^2=1$, $2d\ge1$ and $L=o(\delta^2)$, all three cases are excluded. Nonadjacent strips are separated by order $r$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7.1mm,y=7.1mm,font=\small]
\foreach \x/\d/\p/\s in {-4.9/0.866025404/1/+1,4.9/0.5/1.732050808/-1}{
 \begin{scope}[shift={(\x,0)}]
 \node at (0,2.48) {$\sigma=\s$};
 \begin{scope}
 \clip (-4.18,-1.90) rectangle (4.18,1.90);
 \fill[blue!4] (-4.32,0) rectangle (4.32,2.05);
 \foreach \i in {-8,...,8}{
  \pgfmathsetmacro{\xx}{\i*\d}
  \pgfmathsetmacro{\odd}{mod(abs(\i),2)}
  \pgfmathsetmacro{\zz}{(0.25+0.5*\odd)*\p}
  \pgfmathsetmacro{\ww}{(0.20+0.5*\odd)*\p}
  \draw[black!15] (\xx,-2.1)--(\xx,2.1);
  \foreach \n in {0,1,2}{
   \fill[black!80] (\xx,{-\zz-\n*\p}) circle (1.65pt);
  }
  \foreach \n in {1,2}{
   \fill[blue] (\xx,{\ww+\n*\p}) circle (1.65pt);
  }
 }
 \foreach \i in {-7,-5,...,7}{
  \fill[blue] ({\i*\d},{0.7*\p}) circle (1.65pt);
 }
 \foreach \i in {-8,-6,...,8}{
  \draw[brown!85!black,thick] ({\i*\d},{0.2*\p}) ++(-.099,-.099)--++(.198,.198)
                  ({\i*\d},{0.2*\p}) ++(-.099,.099)--++(.198,-.198);
 }
 \draw[black!72,line width=.55pt] (-4.32,0)--(4.32,0);
 \end{scope}
 \end{scope}
}
\end{tikzpicture}
\caption{The limiting column geometry at a boundary, in units of $h$. On even columns the nearest sites below and above the line have heights $-p/4$ and $p/5$. Each odd column is offset by half a period. Crosses mark the deletions in~\eqref{eq:deletion} as $L\to0$.}
\label{fig:seams}
\end{figure}

\paragraph{Cost of the deletions.}
Condition on $U,V_j$ in the original arrays. By independence of $V_{j+1}$ and the vertical change of variables, the expected number deleted in this column is at most
$(T(z)+\delta)(1+O(L))/p$. The threshold has mean
\[
 \mathbb E T(z)=\frac1p\left(\int_0^{p/2}(1-z)\dd z+
                          \int_{p/2}^p(p-z)\dd z\right)+O(L)
 =\frac12+O(L).
\]
At most $(2L/(dh))(1+O(L))+O(1)$ columns contribute along a boundary of length $2L$.
Multiplying by $bh^2$ and using $dp=b$, the expected area loss per unit length is at most $h(1/2+o(1))$.
The total internal boundary length per unit area is $(1+o(1))/(2r)$. Expectations add without independence between boundaries.

\paragraph{Replacing three rows on the positive model.}
We can do better when $d=b$, $p=1$. In units of $h$, the planar limit along each boundary consists of horizontal rows at intervals of $1/2$ with period $\sqrt3$ along a row. Consecutive rows are offset horizontally by $b$.
On a block of a fixed even number $M_0$ of consecutive columns take a reference column, with even index $i$. Use the lower phase $z\in[0,1)$ at this column. Relative to its last lower site, the limiting heights on the reference column in the upper strip, extended before cropping, are $\tau+\mathbb Z$ for a second phase $\tau$. Explicitly, $\tau$ is the fractional part of $V_{j+1}-V_j+2Y^{-1}(y_i^0)/h$ where $Y$ is odd and the seam is at $y_i^0$ in the coordinates of the lower strip and at $-y_i^0$ in those of the upper strip. The phases $z,\tau$ are independent uniforms conditional on $U$, by conditioning first on $V_j$ for $\tau$.

We now justify the use of this planar limit. Place the origin at the reference crossing. The heights divided by $h$ of sites within a fixed number of rows of the seam differ by $o_{M_0}(1)$ from
\[
 \mathbb Z-z+\ell/2,\qquad
 \mathbb Z-z+\tau+\ell/2
\]
for the lower and upper columns at index difference $\ell$.
Indeed the linearization in these units has derivative $1+O(L+r^2)$ in height, and the seam heights at consecutive indices differ by $O(L)$ in these units. The corresponding horizontal coordinates are $\ell b+o_{M_0}(1)$.
Exclude a fixed small neighborhood of $0,1/2,1$ for $z$ and of $0,1$ for $\tau$. For small $h$ the last lower site and first retained upper site of each column then have the same indices as in the planar limit with $\delta=0$.
In fact the threshold is one unit above the last lower site up to $\delta+o_{M_0}(1)$, and the first surviving upper site is $1+\tau+o_{M_0}(1)$ above it.

Use the highest row of the lower strip as the new zero level and center the horizontal coordinates on a site of this row. Its parity is even if $z<1/2$ and odd otherwise. The first four rows of the upper strip have heights
\[
           \tfrac12+\tau,\quad 1+\tau,\quad
           \tfrac32+\tau,\quad 2+\tau.
\]
The first and third are offset by $b$. Keep the fourth row and all higher ones. Replace the three intervening rows as follows.

\begin{center}
\begin{tabular}{c|rrrrrrr}
$t$ &615&645&699&757&862&921&986\\
$m$ &7&5&3&7&4&5&7\\
$k$ &1&1&1&3&3&4&6
\end{tabular}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.6mm,y=9.6mm]
\foreach \off in {0,7.35}{
\begin{scope}[shift={(\off,0)}]
\begin{scope}
\clip (-.4330127,-.54) rectangle (6.4951905,3.402);
\foreach \x in {-1,...,4}{
 \foreach \y in {0,2.862}{
  \draw[black!50,fill=black!6] ({sqrt(3)*\x},\y) circle[radius=.5];
  \fill ({sqrt(3)*\x},\y) circle[radius=.048];
 }
}
\end{scope}
\end{scope}
}
\begin{scope}
\clip (-.4330127,-.54) rectangle (6.4951905,3.402);
 \foreach \x in {-1,...,4}{
  \foreach \a/\y in {.5/1.362,0/1.862,.5/2.362}{
   \draw[blue,fill=blue!9] ({sqrt(3)*(\x+\a)},\y) circle[radius=.5];
   \fill[blue] ({sqrt(3)*(\x+\a)},\y) circle[radius=.046];
  }
 }
\end{scope}
\begin{scope}[shift={(7.35,0)}]
\clip (-.4330127,-.54) rectangle (6.4951905,3.402);
 \foreach \x/\y in {0/1.86152,0.5/0.50024,0.5/2.36176,0.71129/1.431,1.21129/0.93076,1.21129/1.93124,1.78871/0.93076,1.78871/1.93124,2.28871/1.431,2.5/0.50024,2.5/2.36176,3/1.86152,3.21129/0.93076,3.5/2.36176,3.78871/0.93076}{
  \foreach \j in {-4,0,4}{
   \draw[blue,fill=blue!13] ({sqrt(3)*(\x+\j)},\y) circle[radius=.5];
   \fill[blue] ({sqrt(3)*(\x+\j)},\y) circle[radius=.046];
  }
 }
\end{scope}
\end{tikzpicture}
\caption{One period at $\tau=0.862$: the three original rows, which are removed (left), and the rows that replace them (right). The two gray rows stay fixed. The disks have radius $1/2$ and the pattern repeats horizontally. The coordinates on the right are listed in Appendix~\ref{app:rows}.}
\label{fig:replacements}
\end{figure}

Choose the largest listed $t$ with $t/1000\le\tau$, leaving the block unchanged if none exists. Appendix~\ref{app:rows} exhibits $3m+k$ points per period $m\sqrt3$ between two aligned bounding rows a distance $2+t/1000$ apart. The points have strict clearance from one another and from both rows and are more than $1/2$ from the bounding lines. Increasing the upper height to $2+\tau$ preserves these strict inequalities. The other original rows are at least another $1/2$ away vertically. Thus the displayed patterns work on the surface as well for fixed $M_0$ and small $h$. Insert them in coordinates $(s,w)$ scaled by $h$ and translated to the actual reference site on the highest row of the lower strip. The strict inequalities absorb both the errors in the old coordinates and the error in the metric.

Remove the three rows across the block. Use complete periods in its interior with a vacant horizontal margin of four units of $h$ at each end for these rows. This prevents contacts with unchanged columns or with another replacement. Only $O(1)$ sites are lost to the margins and rounding per block. Ignore incomplete blocks near the two ends of the rectangle, where the original rule still applies. The number of eligible full blocks can be taken to be $(2L/(M_0bh))(1+o_{M_0}(1))$ using just $U$. The gain per block is at least $M_0k/(2m)-O(1)$ because there are $M_0/2$ old sites per row. First let $h$ decrease to zero, then shrink the exceptional phase intervals and let $M_0$ grow. This reduces the expected loss coefficient per boundary length to at most
\[
  \kappa_+=\frac12-\sum_i
       \frac{t_{i+1}-t_i}{1000}\,\frac{k_i}{2m_i}
     =\frac{341179}{840000},
\]
where the sum uses the seven columns and ends with $t_8=1000$. No independence between blocks is required.

\paragraph{Choosing the width.}
Set $\kappa_-=1/2$. Including the interior cost and~\eqref{eq:rectangle} yields
\[
 \limsup_{h\downarrow0} h^{-2/3}D_\sigma(h)
 \le c_\sigma a^2+\frac{\kappa_\sigma}{2a}.
\]
Taking $a=(\kappa_\sigma/(4c_\sigma))^{1/3}$ gives~\eqref{eq:stripbound}. Omitting the replacements gives $5^{1/3}/4$ on the positive model and a spherical spacing coefficient of $1.985940$ to six decimal places.
For $h>d_N(\Sph)$ use $P_{\Sph}(h)<N$ in the upper bound for the deficit and let $h$ decrease to $d_N(\Sph)$. Factoring the difference of squares and using $d_N(\Sph)\sim\sqrt{4\pi/(bN)}$ gives the asserted spacing bound.
Finally~\eqref{eq:smooth} and the uniform upper bound in~\eqref{eq:stripbound} for all sufficiently small model spacings give the weighted estimate.
\end{proof}

\section{Edge errors on a variable-curvature surface}\label{app:variable}

\begin{proposition}\label{prop:mesh}
Let $U\subset M$ be a nonempty open set containing a point with $K\ne0$. In any geodesic triangulation as in Section~\ref{sec:mesh}, for sufficiently small $h$,
\[
         \sum_{T\subset U} e_T\ge c_U h^{-4/3}.
\]
\end{proposition}
\begin{proof}
Restrict centers $x$ to a small closed disk inside $U$ on which $|K|$ is bounded below. Put $\kappa=K(x)$ and $L=(h/|\kappa|)^{1/3}$. Transfer the triangulation on a radius-$24L$ disk by matching normal coordinates to the model of curvature $\kappa$. The relative error in distances between neighboring vertices is $O_U(L^3)$ by the quadratic metric agreement. We claim the transferred vertices joined by model geodesics form a triangulation on the radius-$20L$ disk.

Use projective coordinates of the model with unit differential at the center, in which model edges are straight. The source metric in these coordinates is $I+O_U(L^2)$ with derivatives $O_U(L)$. An edge parametrized at constant speed over $[0,1]$ has acceleration $O_U(Lh^2)$ by the geodesic equation. Its displacement to linear interpolation between its endpoints is $O_U(Lh^2)$, with Lipschitz constant $O_U(Lh)$ in space. The displacement has this same Lipschitz bound on each entire triangle boundary. Indeed at a common endpoint it vanishes, and the angle bound controls the sum of distances to this endpoint by the distance between points on the two edges. This last comparison follows also by the acceleration bound and the corresponding inequality for straight segments.

Extend the two displacement coordinates to each closed face by Lipschitz extension, clipping at the maximum absolute boundary value. These extensions agree on the edges. On a convex coordinate disk covering the radius-$21L$ region and contained in the radius-$23L$ region the resulting displacement is $O_U(Lh)$-Lipschitz. One may restrict to line segments and glue on the finite closed cover by faces. Adding the displacement to the identity therefore gives an injective map with distance ratios $1+O_U(Lh)$. The image covers the radius-$20L$ disk by the uniform displacement bound, for instance by the contraction mapping theorem on a small closed ball around each target. The edges are now straight, and the vertices unchanged. This proves the claim, with fixed shape bounds.

Rescale lengths by $\sqrt{|\kappa|}$. Applying Theorem~\ref{thm:mesh} at spacing $s=h\sqrt{|\kappa|}$ gives a local sum of at least $c s^{-2/3}$. Indeed $\sqrt{|\kappa|}L=s^{1/3}$, and relative edge errors are invariant under this rescaling. The transfer changed their sum by at most
$C_U (L/h)^2 L^3=O_U(h^{-1/3})$, which is smaller. Thus within $22L$ of each allowed center the original sum is at least $c_U h^{-2/3}$. Each triangle occurs for centers of area $O_U(h^{2/3})$. Integration gives the assertion.
\end{proof}

\section{Integer coordinates for the seven replacements}\label{app:rows}

Let $Q=10^5$. Each entry $(x,y)$ specifies the point $(\sqrt3\,x/Q,y/Q)$, repeated horizontally with period $m\sqrt3$. For the column $(t,m,k)$ in Appendix~\ref{app:strips} let $H=2Q+100t$. The bounding rows are at heights $0,H/Q$ with horizontal coordinates $\sqrt3\,\mathbb Z$.

\begingroup
\setlength{\leftmargini}{1.2em}
\fontsize{8.7}{10.8}\selectfont
\begin{itemize}
\setlength{\itemsep}{0pt}
\item
\textbf{615}\enspace $m=7,\ k=1$\enspace $(25949,172154)$ $(52746,81032)$ $(83568,165622)$ $(122650,91998)$ $(150832,180007)$ $(180381,94063)$ $(219619,167437)$ $(249675,81710)$ $(277350,169502)$ $(316432,95878)$ $(342515,188431)$ $(374051,89346)$ $(412555,163879)$ $(447606,83579)$ $(469858,176194)$ $(506794,99319)$ $(536936,184624)$ $(563064,76876)$ $(593206,162181)$ $(630142,85306)$ $(656920,182548)$ $(687445,97621)$
\item
\textbf{645}\enspace $m=5,\ k=1$\enspace $(18930,94490)$ $(43093,197924)$ $(76648,91473)$ $(114146,167531)$ $(147214,82176)$ $(171609,177408)$ $(207569,99153)$ $(235961,186246)$ $(264039,78254)$ $(292431,165347)$ $(328391,87092)$ $(355950,185787)$ $(385854,96969)$ $(423352,173027)$ $(449989,51309)$ $(481070,170010)$
\item
\textbf{699}\enspace $m=3,\ k=1$\enspace $(9211,98722)$ $(33982,189053)$ $(66018,80847)$ $(90789,171178)$ $(124772,90331)$ $(144835,206892)$ $(182438,95265)$ $(217562,174635)$ $(247257,60430)$ $(275228,179569)$
\item
\textbf{757}\enspace $m=7,\ k=3$\enspace $(26524,186856)$ $(55259,92871)$ $(84115,179539)$ $(115972,96117)$ $(150228,224984)$ $(173709,94296)$ $(206720,176360)$ $(231160,84208)$ $(262975,198945)$ $(288358,97965)$ $(319865,181785)$ $(347455,72657)$ $(377602,183511)$ $(408438,98946)$ $(434896,196009)$ $(465104,79691)$ $(491562,176754)$ $(522398,92189)$ $(551252,180555)$ $(580135,93915)$ $(611642,177735)$ $(642262,72011)$ $(668840,191492)$ $(697667,100203)$
\item
\textbf{862}\enspace $m=4,\ k=3$\enspace $(0,186152)$ $(50000,50024)$ $(50000,236176)$ $(71129,143100)$ $(121129,93076)$ $(121129,193124)$ $(178871,93076)$ $(178871,193124)$ $(228871,143100)$ $(250000,50024)$ $(250000,236176)$ $(300000,186152)$ $(321129,93076)$ $(350000,236176)$ $(378871,93076)$
\item
\textbf{921}\enspace $m=5,\ k=4$\enspace $(50000,50012)$ $(50000,242088)$ $(66102,146050)$ $(116102,96038)$ $(116102,196062)$ $(173698,89027)$ $(173698,203073)$ $(221131,146050)$ $(248340,54720)$ $(251566,236741)$ $(278869,146050)$ $(326302,89027)$ $(326302,203073)$ $(383898,96038)$ $(383898,196062)$ $(433898,146050)$ $(450000,50012)$ $(450000,242088)$ $(495920,113930)$
\item
\textbf{986}\enspace $m=7,\ k=6$\enspace $(23446,91392)$ $(23906,207566)$ $(81154,194541)$ $(81157,94533)$ $(136760,221478)$ $(136763,121470)$ $(193064,99284)$ $(193064,199316)$ $(243064,149300)$ $(250000,50016)$ $(250000,248584)$ $(300008,100008)$ $(306882,199305)$ $(350732,52149)$ $(363172,221576)$ $(400726,103557)$ $(420098,204846)$ $(450000,50016)$ $(466683,145759)$ $(514506,201799)$ $(516683,95743)$ $(571993,211145)$ $(574312,89566)$ $(618961,152977)$ $(648417,244103)$ $(649746,51301)$ $(676676,150038)$
\end{itemize}
\endgroup
For each list the following integer tests suffice. There are $3m+k$ entries with $0\le x<mQ$ and $Q/2<y<H-Q/2$. For each point put $d=\min(x\bmod Q, Q-(x\bmod Q))$ and check
\[
           3d^2+\min(y,H-y)^2>Q^2 .
\]
For each pair of distinct entries set $a=|x-x'|$ and check $3\min(a,mQ-a)^2+(y-y')^2>Q^2$.
These are the squared distances to the nearest bounding sites and the nearest periodic images. Distinct translates of one entry are separated by at least $m\sqrt3$.
All tests and the weighted sum for $\kappa_+$ are checked by the Lean theorem \texttt{PackingRows.rows}, and independently by the exact-arithmetic script described in Section~\ref{sec:verification}.
For example, for $t=862$ we have $H=286200$, and the point $(50000,50024)$ has $d=50000$ and $\min(y,H-y)=50024$, so $3d^2+\min(y,H-y)^2=Q^2+2400576$; in the original units its squared distance to the bounding site at the origin is $3/4+0.50024^2=1.0002400576$. This is the smallest of all clearances in the list for $t=862$.
\end{appendices}

\end{document}